\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,fancyhdr,xcolor}
\definecolor{ink}{RGB}{21,59,79}
\usepackage[colorlinks=true,allcolors=ink,pdftitle={A large irreducible factor of every sufficiently large even Bernoulli polynomial},pdfauthor={Sultan Zhanakhmetov}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\F}{\mathbb F_p}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\e}{\mathrm e}
\newcommand{\HH}{\mathcal H}

\allowdisplaybreaks
\title{\color{ink}\LARGE\bfseries A large irreducible factor of every sufficiently\\[3pt] large even Bernoulli polynomial}
\author{Sultan Zhanakhmetov\\[2pt]\small\texttt{sultan.zhanakhmetov@gmail.com}}
\date{23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that for every sufficiently large even integer $N$, the largest degree of an irreducible factor of the Bernoulli polynomial $B_N(X)$ over the rationals is at least
$N-O(\sqrt N\log\log N/\log N)$. A Newton polygon restricts factor degrees in terms of roots of lower-degree Bernoulli polynomials over prime fields. We bound their total multiplicity by combining a Hankel determinant with a Wronskian argument in Stepanov's method. To treat large degrees, we partition the integers near $\sqrt N$ into short arithmetic progressions on which $N\bmod(n-1)$ is quadratic. Four differencing steps, a second derivative estimate and an upper-bound sieve exclude factor degrees between $N^{31/60}$ and $N/2$. A discrepancy estimate for primes handles the smaller degrees down to the stated scale.
\end{abstract}

\section{Introduction}
Write $B_j(X)$ for the Bernoulli polynomials given by
\[
 \frac{z e^{Xz}}{e^z-1}=\sum_{j\ge0}B_j(X)\frac{z^j}{j!},\qquad B_j=B_j(0).
\]
The irreducibility problem for Bernoulli polynomials goes back at least to Carlitz \cite{Car} and Brillhart \cite{Bri}. The conjecture is that $B_N$ is irreducible over $\Q$ for every positive even $N$. We study the largest degree of an irreducible factor at each index.
\begin{thm}\label{main}
There are absolute constants $C,N_0$ such that, for every even $N\ge N_0$, any divisor in $\Q[X]$ of $B_N(X)$ of degree $d\le N/2$ satisfies
\[
 d\le C\sqrt N\,\frac{\log\log N}{\log N}.
\]
In particular, one irreducible factor has degree at least $N-C\sqrt N\log\log N/\log N$.
\end{thm}
The estimate allows a small complementary factor. It is uniform in $N$ and uses no hypothesis on zeros of Dedekind zeta functions. The author's earlier manuscript \cite{SZ} considers irreducibility on a density-one set. We give the local argument from that manuscript below. No density theorem is used here.

Patel and Siksek \cite{PS} use a dyadic Newton polygon in their study of the Galois action on Bernoulli roots. Here we use many odd primes $p$ near $P=\sqrt N$. Write $r_p=N\bmod(p-1)$. In a suitable range a factor of degree $d\le N/2$ forces $d/r_p$ to lie close to an integer. Our main analytic task is to contradict these simultaneous constraints uniformly as $d/P$ grows. We also need to vary the range of $r_p$ when $d/P$ tends to zero.

The study of Bernoulli values modulo primes includes the work of Garaev, Luca and Shparlinski \cite{GLS}. Ghosh and Ward \cite{GW} study zeros in prime fields for a different family of polynomials of degree comparable to $p$, obtained by truncating power series. Our auxiliary polynomials exploit short sums of shifted powers arising from the difference equation for $B_r$. For related Hankel determinants see Dilcher and Jiu \cite{DJ}. Here a unit translation changes a Hankel matrix by a matrix of rank at most one. This propagates orders of vanishing. Throughout, logarithms are natural and $\|u\|=\dist(u,\Z)$.

\paragraph{Outline of the proof.}
Put $D=\log\log P/\log P$. Lemma~\ref{local} turns a rational divisor into a bound for the distance from $d/r_p$ to the nearest integer. Lemma~\ref{exceptions} makes that bound $O(\sqrt{PD/r_p})$ outside a sparse set of primes. For $d$ close to the lower cutoff we choose $r_p$ between $3d$ and $4d$. This keeps the distance bounded away from zero even when $d/P$ tends to zero. For $d/P$ large, the same choice is impossible because $r_p<p$. Lemmas~\ref{six} and~\ref{sieve} instead bound the number of primes at which the distance can be small. The proof of Theorem~\ref{main} combines the two estimates with the intermediate ranges.
\section{Local restrictions on a rational factor}
For $2\le r\le p-2$ the coefficients of $B_r$ are $p$-integral by von Staudt--Clausen. Let $\nu(a)$ be the order of vanishing at $a\in\F$ after reduction and put
\[
 A_m=\{a\in\F:\nu(a)\ge m\},\qquad Z_p(r)=|A_1|,\qquad
 b_p(r)=\sum_{a\in\F}\nu(a).
\]
We use the identities
\begin{equation}\label{ids}
 B_j'(X)=jB_{j-1}(X),\qquad
 B_j(X+1)-B_j(X)=jX^{j-1}\quad(j\ge1).
\end{equation}
\begin{lem}[Local degree criterion, cf.\ \cite{SZ}]\label{local}
Suppose $N=q(p-1)+r$, where $p$ is prime, $4\le r<q<p$ and $b_p(r)<r-1$. Any rational factor of $B_N$ of degree $d<N-pr$ satisfies
\[
 \dist(d,r\Z)\le b_p(r).
\]
\end{lem}
\begin{proof}
We use the von Staudt--Clausen theorem and the classical Kummer congruences \cite{IR,Was}. The multiplication formula gives
\[
 pB_N(X)\equiv\sum_{i=0}^{p-1}(X+i)^N
 \equiv-\binom{q-1}{r}(X^p-X)^r\pmod p .
\]
Indeed the terms with positive Bernoulli index in the multiplication formula contain $p^jB_j\equiv0\bmod p$. For the second congruence put $Y=X^p-X$, $z=X+i$, and expand $z^{p-q+r}(z+Y)^{q-1}$. Here $z^p=z+Y$ in the residue field polynomial ring. The powers of $z$ are positive and smaller than $2(p-1)$, and only exponent $p-1$ survives the sum. Indeed, for $p\le j<2(p-1)$ the only possibly contributing index in the expansion of $(X+i)^j$ is $p-1$, and $\binom{j}{p-1}$ vanishes modulo $p$ by Lucas. The sum of the constant term over $i$ vanishes as well.

The scalar $\binom{q-1}{r}$ is a unit since $r\le q-1<p$. The last unit coefficient is at index $pr$, and the leading coefficient is $p$. The Newton edge from $(pr,0)$ to $(N,1)$ gives one irreducible local factor of degree $N-pr$ since its height is one. A rational factor as in the statement cannot contain it.

For $a\in\{0,\ldots,p-1\}$ let $m=\nu(a)\le r-2$. For $0\le j\le m$,
\[
 \frac{B_{N-j}(a)}{N-j}\equiv\frac{B_{r-j}(a)}{r-j}\pmod p .
\]
At zero this is Kummer's congruence for even indices, with Euler factors equal to one modulo $p$, and vanishing for odd indices greater than one. Equation~\eqref{ids} gives the integer translates. The denominators and the binomial coefficients $\binom Nj,\binom rj$ are units because $N\bmod p=p-q+r>r$.
Hence the coefficients of $pB_N(a+Z)$ below index $m$ have valuation at least two, the coefficient at $m$ has valuation one, and the first unit coefficient occurs at $r$. There are $r$ roots reducing to $a$, counted with multiplicity. If $m<r/2$ the segment from $(m,1)$ to $(r,0)$ is a Newton edge, since its line has ordinate less than two to the left down to index zero. Its slope is $-1/(r-m)$. Any root on that edge has local degree divisible by $r-m$, since its valuation has reduced denominator $r-m$. The edge supplies exactly $r-m$ such roots, so they form one local irreducible factor. This also explains the height-one argument for the last edge above. The degree contributed by this class is within $m$ of either $0$ or $r$. For $m\ge r/2$ the same distance bound is automatic. All integral roots have been counted by the displayed reduction. More explicitly, the contribution $d_a$ of each residue class satisfies $|d_a-\epsilon_a r|\le\nu(a)$ for some $\epsilon_a\in\{0,1\}$. Summing gives $|d-r\sum_a\epsilon_a|\le b_p(r)$.
\end{proof}

\section{Multiplicity and distinct roots}
\begin{thm}\label{mult}
For $2\le r\le p-2$ and integers $m\ge1$,
\[
 |A_m|\le12r/m^2,\qquad b_p(r)\le4\sqrt{3rZ_p(r)}.
\]
\end{thm}
\begin{lem}\label{spacing}
If $a,a+h\in A_m$ and $1\le h<m\le r$, then $h=1$ and $a=0$ in $\F$.
\end{lem}
\begin{proof}
Differentiate the difference over $h$ steps $t$ times for $0\le t<h$ and evaluate at $a$. The scalar factors are units, so
\[
 \sum_{j=0}^{h-1}(a+j)^{r-1-t}=0.
\]
All exponents are positive. If $v$ nonzero bases $x_i$ remain, the first $v$ equations have Vandermonde matrix on the distinct $x_i^{-1}$, with unknowns $x_i^{r-1}$. This is impossible for $v>0$. The bases are distinct, so $v=0$ gives the stated exception.
\end{proof}

\begin{lem}\label{prop}
Suppose $a\in A_m$, $m\le r$, and $2s-2<m$. Define
\[
 \HH_s(X)=\left(\frac{B_{r-i-j}(X)}{r-i-j}\right)_{0\le i,j<s},
 \qquad H_s(X)=\det\HH_s(X).
\]
Then $\deg H_s=s(r-s+1)$ and for every integer $|t|<s$,
\begin{equation}\label{shift}
 \ord_{a+t}H_s\ge(s-|t|)(m-s-|t|+1).
\end{equation}
\end{lem}
\begin{proof}
The leading coefficient in degree $s(r-s+1)$ is the Cauchy determinant
\[
 \det\left(\frac1{r-i-j}\right)_{0\le i,j<s}
 =\frac{\prod_{i<j}(j-i)^2}{\prod_{i,j}(r-i-j)}\ne0\quad\text{in }\F.
\]
By differentiation the $(i,j)$ entry at $a+Z$ is divisible by $Z^{m-i-j}$.
Every minor of size $v$ is therefore divisible by
\[
 Z^{vm-2\sum_{j=s-v}^{s-1}j}=Z^{v(m-2s+v+1)}.
\]
The exponent is increasing for $1\le v\le s$.
By \eqref{ids}, $\HH_s(X+1)-\HH_s(X)=X^{r-2s+1}V(X)V(X)^{\mathsf T}$,
where $V(X)=(X^{s-1},\ldots,1)^{\mathsf T}$. Telescoping in either direction gives rank at most $|t|$ over $\F(Z)$ for the difference of the matrices at $a+t+Z$ and $a+Z$. Write the first matrix as the second plus the difference and expand the determinant. Every surviving product of complementary minors has a minor of size at least $s-|t|$ from $\HH_s(a+Z)$. The stated divisibility gives \eqref{shift}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mult}]
Only $1\le m\le r$ matters. Take $s=\lceil m/2\rceil$. If both $0$ and $1$ belong to $A_m$, discard one. At least $|A_m|/2$ points remain. By Lemma~\ref{spacing} their sets of shifts $|t|<s$ are disjoint even modulo $p$, since $2s-2<m$. For each retained point the lower bounds in \eqref{shift} sum to
\[
 W=s^2(m-2s+2)+\frac{s(s-1)(2s-1)}3\ge\frac{s^2m}{3},
\]
as follows on substituting $m=2s$ or $2s-1$. Thus
$|A_m|s^2m/6\le s(r-s+1)$, giving the first bound. For $Z=Z_p(r)>0$,
\[
 b_p(r)=\sum_{m\ge1}|A_m|
 \le\int_0^\infty\min(Z,12r/x^2)\,dx=4\sqrt{3rZ}.
\]
The case $Z=0$ is immediate.
\end{proof}

\subsection{Distinct roots away from short relations}
For all sufficiently large $p$ put
\[
 k=r-1,\qquad H=\left\lfloor\frac{\log p}{1000\log\log p}\right\rfloor.
\]
\begin{lem}\label{step}
If $\min_{1\le u<H^5}\dist(uk,p\Z)>p^{1/20}$, then $Z_p(r)\ll p/H$ uniformly for $2\le r\le p-2$.
\end{lem}
We first establish an independence criterion.
\begin{lem}\label{ind}
Let $h<p$, $A<p$, $B\ge2$ be positive integers and $n=AB^h$.
If
\[
 \min_{1\le d<B}\dist(dk,p\Z)>2hn^2+2A,
\]
then the functions
\[
 X^a\prod_{j=0}^{h-1}(X+j)^{ke_j},
 \qquad 0\le a<A,\quad 0\le e_j<B,
\]
are independent over $K=\F(X^p)$.
\end{lem}
\begin{proof}
The constants of $d/dX$ in $\F(X)$ are precisely $K$, by the basis $1,X,\ldots,X^{p-1}$ over $K$. Recall that a Wronskian vanishes exactly for dependence over the constants. For completeness, divide all functions by the first nonzero one, which scales the Wronskian by the corresponding power by the product rule. Expanding along the column of $1$ reduces vanishing to the Wronskian of the derivatives of the remaining quotients. Induction gives a nontrivial constant linear combination of those quotients with derivative zero. This proves the criterion in the present characteristic.

In a minimal relation on $s$ functions $f_i$, the Wronskians $W_i$ of the $s-1$ functions other than $f_i$ are all nonzero. Their signed values are proportional to the relation coefficients by the cofactor formula, hence $W_i/W_j\in K^\times$. Write $Q=\prod_{j<h}(X+j)$, with indices starting at zero. Logarithmic differentiation and induction give
\[
 f_i^{(t)}=f_iP_{i,t}/Q^t,\qquad \deg P_{i,t}\le t(h-1).
\]
Indeed the next numerator is $QP_{i,t}'+(Q f_i'/f_i-tQ')P_{i,t}$. Therefore
\[
 W_i=\frac{\prod_{j\ne i} f_j}{Q^{(s-1)(s-2)/2}}R_i,\qquad
 \deg R_i\le (h-1)(s-1)(s-2)/2.
\]
At $X=-v$ the order of $W_i/W_j$ is a multiple of $p$. It differs from $k(e_{jv}-e_{iv})$ by at most $A+hn^2$, including the powers of $X$ at $v=0$. Thus all exponent vectors agree. Cancelling the common product contradicts the independence of the powers $X^a$ over $K$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{step}]
Let $T_h$ count the distinct roots in $\F$ of $\mathcal S_h(X)=\sum_{j<h}(X+j)^k$, starting at $j=0$. If $u$ roots of $B_r$ lie in $x,\ldots,x+H$, use $u\le 1+\binom u2$. Each pair at distance $h$ gives a root of $\mathcal S_h$ by \eqref{ids}. Summing over $x\in\F$ yields
\begin{equation}\label{pairs}
 (H+1)Z_p(r)\le p+\sum_{h=1}^H(H+1-h)T_h.
\end{equation}
We show in this case that $T_h\ll p/H^2$ uniformly for $1\le h\le H$.
Set $Q=\prod_{j<h}(X+j)$ and
\[
 A=H^8,\quad B=C=H^5,\quad J=H^7.
\]
For $n=AB^h$ we have $2hn^2+2A<p^{1/20}$ for large $p$, since $H\log H\le(\log p)/1000$. With $Y_j=(X+j)^k$, take
\[
 \Phi(X)=\sum_{\substack{0\le a<A,\ 0\le c<C\\
                    \mathbf e\in\Z_{\ge0}^h,\ |\mathbf e|<B}}
 \lambda_{a,c,\mathbf e} X^{a+pc}\prod_{j<h}Y_j^{e_j},
 \qquad |\mathbf e|=\sum_j e_j,\quad \lambda_{a,c,\mathbf e}\in\F .
\]
For $0\le t<J$ multiply $\Phi^{(t)}$ by $Q^t$. Before evaluation each summand is $X^{pc}\prod Y_j^{e_j}$ times a polynomial of degree at most $a+t(h-1)$, by the same differentiation rule, now leaving $X^a$ in the numerator. At a zero of $\mathcal S_h$ in $\F$ substitute $X^p=X$ and $Y_{h-1}=-\sum_{j<h-1}Y_j$. Require all coefficients of this formal polynomial in $X,Y_0,\ldots,Y_{h-2}$ to vanish. The number of conditions is at most
\[
 J(A+C+hJ)\binom{B+h-2}{h-1},
\]
whereas the number of unknowns is $AC\binom{B+h-1}h$. The ratio of the number of unknowns to the displayed upper bound is
\[
 \frac{AC}{J(A+C+hJ)}\frac{B+h-1}{h}
 \ \ge\ \frac{H^{13}}{3H^{15}}\,\frac{H^5}{H}
 =\frac{H^2}{3}.
\]
This exceeds one for sufficiently large $p$, including when $h=1$ and the substitution removes the only $Y$ variable. By Lemma~\ref{ind}, a nonzero coefficient vector yields $\Phi\ne0$, since each coefficient grouped over $c$ is a polynomial in $X^p$.
As $J<p$, every counted zero outside $Q=0$ has multiplicity at least $J$ in $\Phi$. Thus
\[
 T_h\le h+(A+pC+kB)/J\ll p/H^2.
\]
Equation~\eqref{pairs} now yields $Z_p(r)\ll p/H$.
\end{proof}
\begin{lem}\label{exceptions}
Among primes $P<p<1.1P$ with $2\le r_p\le p-2$, at most $P^{1/20+o(1)}$ fail the hypothesis of Lemma~\ref{step} for $r=r_p$. For every remaining prime in this range,
\begin{equation}\label{b}
 b_p(r_p)\ll\sqrt{r_p P D},\qquad D=\frac{\log\log P}{\log P}.
\end{equation}
\end{lem}
\begin{proof}
Failure gives $u(r_p-1)=ap+b$ with $1\le u\le(\log(2P))^5$, $|a|\le u+1$, $|b|\le(2P)^{1/20}$. Thus
\[
 p-1\mid u(N-1)-a-b.
\]
Each integer on the right is positive for large $P$ and has $P^{o(1)}$ divisors by the elementary divisor bound. Count triples and apply Theorem~\ref{mult} and Lemma~\ref{step}.
\end{proof}
\section{A shrinking prime window}
Let $P=\sqrt N$ and $\e(x)=\exp(2\pi i x)$. This section gives a discrepancy estimate uniform in both endpoints. We include the details of the differencing inequalities because their normalizations also enter Lemma~\ref{six}.

\subsection{Two elementary estimates}
We use the classical method of van der Corput \cite{GK}. If $z_n$ is supported on at most $Y$ consecutive integers and $1\le M\le Y$, then
\begin{equation}\label{vd}
 \left|\sum_n z_n\right|^2\le
 \frac{Y+M-1}{M^2}
 \left(M\sum_n|z_n|^2+
 2\sum_{j=1}^{M-1}(M-j)\Re\sum_n z_{n+j}\overline{z_n}\right).
\end{equation}
Indeed, extend by zero, sum $\sum_{i=1}^M z_{n+i}$ over $n$, apply Cauchy's inequality on the support of the moving sum, and expand the square. Keeping the real parts until after any outer summation preserves cancellation in that variable.

We also use the following estimate on a real interval containing $Y$ consecutive integers. If $g$ is twice continuously differentiable and $\mu\le |g''|\le C\mu$, then
\begin{equation}\label{second}
 \left|\sum_n \e(g(n))\right|\ll_C Y\sqrt\mu+\mu^{-1/2}.
\end{equation}
For $\mu\ge1/16$ or $Y=1$ this is immediate. Otherwise conjugate if needed to make $g''>0$. The consecutive increments $u_n=g(n+1)-g(n)$ increase by between $\mu$ and $C\mu$ at each step, by integrating $g''$ over a unit square. Set $\delta=\sqrt\mu$. By spacing, the number of increments within $\delta$ of an integer is
$O_C((1+Y\mu)(1+\delta/\mu))$. The others form $O_C(1+Y\mu)$ runs in strips $[k+\delta,k+1-\delta]$. On each run telescope
\[
 \e(g(n))=\frac{\e(g(n))-\e(g(n+1))}{1-\e(u_n)}.
\]
The weights $(1-\e(u_n))^{-1}=(1+i\cot(\pi u_n))/2$ have supremum and total variation $O(1/\delta)$ on a run. Adding the last term separately yields \eqref{second}.

\subsection{Prime sums}
\begin{lem}\label{prime}
For every interval $I\subset(P,1.1P)$ and $1\le |h|\le P^{1/14}$ integral,
\[
 \sum_{p\in I}(\log p)\e(hN/(p-1))\ll_\eta P^{13/14+\eta}
\]
for any fixed $\eta>0$, uniformly in $h$.
\end{lem}
\begin{proof}
Write $f(x)=hN/(x-1)$. We have $|f''(x)|\asymp |h|/P$ and
$2f''(x)+xf'''(x)=-2hN(x+2)/(x-1)^4$ of constant sign and magnitude $\asymp |h|/P$.
Use Vaughan's identity \cite{IK} with $U=V=\lfloor P^{1/6}\rfloor$,
\[
 \Lambda=\Lambda_{\le V}+\mu_{\le U}*\log
 -\mu_{\le U}*\mathbf1*\Lambda_{\le V}
 +(\mu_{>U}*\mathbf1)*\Lambda_{>V}.
\]
Here subscripts truncate the indicated arithmetic functions and $*$ is Dirichlet convolution. To verify the identity, use $\log=\mathbf1*\Lambda$ in the second term and $\mu*\mathbf1$ equal to the convolution identity. The first term vanishes on $I$.

\emph{Type I.} The next two terms have outer index $m\le UV$. Their coefficients are respectively $\mu_{\le U}(m)$ and $-(\mu_{\le U}*\Lambda_{\le V})(m)$, bounded by $1+\log m$ in absolute value, with inner weights $\log n$ and $1$. On $mn\in I$, the second derivative in $n$ has magnitude $\asymp |h|m^2/P$. By \eqref{second}, sums over any subinterval are
\[
 \ll (P/m)\sqrt{|h|m^2/P}+\sqrt{P/|h|}/m.
\]
Partial summation costs at most $O(\log P)$ for the inner weight. Summing over $m$ gives
\[
 \ll (\log P)^2\left(UV\sqrt{|h|P}+
 (1+\log P)\sqrt{P/|h|}\right)
 \ll_\eta P^{1/3+1/2+1/28+\eta}.
\]
The exponent before $\eta$ is $73/84<13/14$.

\emph{Type II.} Split the last term into dyadic rectangles, interchanging variables so $m\asymp L$, $n\asymp K$, $L\ge K\gg P^{1/6}$ and $LK\asymp P$. Both coefficient sequences are $O_\eta(P^\eta)$ for arbitrarily small $\eta$. For the resulting bilinear sum $T$ with $mn\in I$, Cauchy's inequality in $m$ followed by differencing in $n$ with $R=\lfloor P^{1/7}\rfloor$ gives
\[
 |T|^2\ll_\eta P^\eta\left(\frac{P^2}R+
 \frac{LK}R\sum_{j=1}^R\sum_{n\asymp K}
 \left|\sum_{m\in I_{n,j}}\e(f(m(n+j))-f(mn))\right|\right).
\]
To see the order of summation explicitly, write the coefficients as $\alpha_m,\gamma_n$ and let $z_{m,n}=\gamma_n\mathbf1_{mn\in I}\e(f(mn))$ on the rectangle, zero elsewhere. Cauchy's inequality costs $\sum_m|\alpha_m|^2\ll_\eta LP^\eta$. Apply \eqref{vd} for each $m$ with $M=R$, $Y\ll K$ and sum over $m$ before taking absolute values. The diagonal costs $O_\eta(L^2K^2P^\eta/R)$. In each off-diagonal correlation the coefficient $\gamma_{n+j}\overline{\gamma_n}$ is independent of $m$, so the sum over $m$ remains intact. Throughout we may start with arbitrarily small auxiliary exponents and absorb their sum into $\eta$. The interval $I_{n,j}$ imposes both product conditions and the dyadic restrictions. For the inner phase the second derivative in $m$ is $(n+j)^2 f^{\prime\prime}(m(n+j))-n^2 f^{\prime\prime}(mn)$. The derivative in $v$ of $v^2 f''(mv)$ is $v(2f''(mv)+mvf'''(mv))$, of constant sign and magnitude $\asymp |h|/L$. The second derivative test therefore bounds the innermost sum by $O(\sqrt{|h|Lj}+\sqrt{L/(|h|j)})$. Indeed the derivative in $v$ has fixed sign on the segment from $n$ to $n+j$, so integration gives a second derivative in $m$ of magnitude $\asymp j|h|/L$. Apply \eqref{second}. Using $\sum_{j\le R}\sqrt j\ll R^{3/2}$ and $\sum_{j\le R}j^{-1/2}\ll R^{1/2}$ now gives
\[
 |T|^2\ll_\eta P^{2+\eta}
 \left(R^{-1}+\sqrt{|h|R/L}+(L|h|R)^{-1/2}\right)
 \ll_\eta P^{2-1/7+\eta},
\]
since $L\gg\sqrt P$ and $(1/14+1/7-1/2)/2=-1/7$. The last term in parentheses is $O(P^{-9/28})$. Absorb dyadic logarithms by adjusting $\eta$ and remove prime powers of total weight $O(\sqrt P\log^2P)$.
\end{proof}

For $n>1$ set $F(n)=N/(n-1)$, $x_n=(n-1)/P$, $y_n=\{F(n)\}$ and $r_n=P x_n y_n$. Fix
\[
 I=(1.02,1.08),\qquad J=(0.06,0.09).
\]
For any intervals $U\subset I$ and $V\subset(0,1)$, the weighted Erd\H{o}s--Tur\'an inequality with cutoff $\lfloor P^{1/14}\rfloor$ and Lemma~\ref{prime} give
\begin{equation}\label{box}
 \sum_{x_p\in U,\,y_p\in V}\log p
 = |V|\sum_{x_p\in U}\log p+O(P^{13/14+1/1000}).
\end{equation}
In detail, put $M=\lfloor P^{1/14}\rfloor$ and $W_U=\sum_{x_p\in U}\log p$. Apply the interval form of the discrepancy inequality to the points $y_p$ with positive weights $\log p$ (equivalently, approximate the weights by rational multiplicities, then pass to the limit). The absolute error is at most a constant times
\[
 \frac{W_U}{M+1}
 +\sum_{h=1}^M\frac1h
 \left|\sum_{x_p\in U}(\log p)\e(hN/(p-1))\right|
 \ll P^{13/14}+P^{13/14+1/2000}\log P.
\]
Here $W_U\ll P$ by the prime number theorem on the full interval. Since $\log P\ll P^{1/2000}$ this gives \eqref{box}. Open or half-open endpoints follow by limits. No asymptotic for primes on a shrinking interval is required.

\section{Quadratic remainders on arithmetic progressions}
\begin{lem}\label{six}
Let $P^{1/30}\le t=d/P\le P/2$, $1\le l\le P^{0.00005}$ and $1\le h\le\log P$, with $l,h$ integers. Then
\[
 S_l(h)=\sum_{\substack{x_n\in I,\ y_n\in J\\ l\mid n}}
 \e(hd/r_n)\ll P^{1-0.0006}.
\]
\end{lem}
\begin{proof}
\emph{Choice of the step.}
Partition the real interval $x_n\in I$ in the $n$ variable into blocks of length $P^{0.45}$ with a possible shorter final block. At each centre $c$ use Dirichlet approximation to choose integers $a,b$ with
\[
 1\le b\le P^{0.2},\qquad |bF'(c)-a|\le 2P^{-0.2}.
\]
Discard blocks for which the latter distance is smaller than $P^{-0.201}$. For fixed $b$, the set of such centres is covered by $O(b)$ intervals of length $O(P^{0.799}/b)$, since $F'$ is bounded and $F''\asymp 1/P$. Enlarging each by a block length on either side and counting integers costs in total
\[
 \ll\sum_{b\le P^{0.2}}(P^{0.799}+bP^{0.45})\ll P^{0.999}.
\]
On a retained block put $\beta=|bF'(c)-a|$. The variation of $bF'$ is $O(P^{-0.35})=o(\beta)$.

\emph{Partition on a retained block.}
Split multiples of $l$ into the $b$ residue classes modulo $bl$ divisible by $l$. Split each class into consecutive pieces of at most $\lfloor P^{0.1998}/l\rfloor$ terms. There are at most
\[
 O(P^{0.55+0.2}+P^{0.8002})
\]
pieces in total. There is at most one incomplete piece per class per block. There are $O(P/l)$ terms in all, and each full piece contains at least $P^{0.1998}/(2l)$ terms. These two counts explain why no factor of $l$ is lost. Write $n(u)=n_0+blu$ within a piece. The function $F(n(u))-alu$ is monotone with derivative of magnitude $\asymp l\beta$ and total variation $O(l\beta P^{0.1998}/l)=O(P^{-0.0002})$. The condition $y_{n(u)}\in J$ at integral $u$ selects at most two intervals, each with a fixed integer $q_0$ such that
\[
 v(u)=F(n(u))-alu-q_0\in J.
\]
For real $u$ in that interval put
\[
 R(u)=\frac{N-(n(u)-1)(q_0+alu)}P
      =\frac{n(u)-1}{P}v(u).
\]
Thus $R=r_{n(u)}/P$ at integer arguments. This quadratic satisfies
\[
 R\asymp1,\quad |R'|\asymp l\beta,\quad
 R''=-2abl^2/P=O(l^2 P^{-0.6}).
\]
Indeed the term $blv/P$ in $R'$ is $O(lP^{-0.8})$, and $|a|\ll b$.

\emph{Derivative test.}
Write $A=R'/R$ and $B=R''/(2R)$ at the point in question. As $R(u+z)/R(u)=1+Az+Bz^2$, extracting the sixth coefficient of $(1+Az+Bz^2)^{-1}$ gives
\[
 (ht/R)^{(6)}=\frac{720ht}{R}
 (A^6-5A^4B+6A^2B^2-B^3).
\]
Here $B$ is a local coefficient, unrelated to the Bernoulli numbers. Since $|B/A^2|\ll P^{-0.198}$, the derivative is positive and between $\lambda$ and $C\lambda$ with $\lambda=c_0 ht(l\beta)^6$ for fixed absolute $c_0>0$ sufficiently small and $C$ sufficiently large. Uniformly,
\[
 P^{1/30-1.206}\ll\lambda\ll P^{-0.1996}.
\]
The lower exponent is $1/30-6(0.201)$. For the upper bound we used $h\le\log P$, $t\le P/2$ and $1+6(0.00005)-6(0.2)=-0.1997$, absorbing $\log P$ in $P^{0.0001}$.

\emph{Truncation.}
If an interval contains $Y<P^{0.199}$ integers, estimate its sum by $Y$. All such intervals together cost
\[
 O(P^{0.8002+0.199})=O(P^{0.9992}).
\]
On each remaining interval take the closed span of its $Y$ integers and put $g=ht/R$. On that span
\begin{equation}\label{budget}
 \lambda Y^6\gg P^{1/30-1.206+6(0.199)}=P^{8/375}.
\end{equation}

\emph{Four differencing steps.}
We give the argument explicitly to track the losses at the endpoints. For comparison, Arias de Reyna \cite{AR} gives an explicit higher derivative estimate. We include the differencing argument so that the proof here is independent of that estimate. Only \eqref{vd} and \eqref{second} are needed here.
Choose an integer $M$ with $2\le M\le Y/10$. Put $\Delta_jg(u)=g(u+j)-g(u)$. For $\mathbf j=(j_1,\ldots,j_s)$, $1\le j_i<M$, let
\[
 U_{\mathbf j}=\frac1Y
 \left|\sum_{u}\e(\Delta_{j_s}\cdots\Delta_{j_1}g(u))\right|,
\]
where $u$ runs over the original integers with the last $\sum_i j_i$ removed. Thus $U_\varnothing$ is the normalized sum to be estimated. Every shifted argument stays inside the original span. We normalize by the original $Y$ at every step. For $0\le s<4$, \eqref{vd} with zero extension gives
\[
 U_{\mathbf j}^2\ll M^{-1}+
  M^{-1}\sum_{j=1}^{M-1}U_{(\mathbf j,j)} .
\]
Write $E_s=M^{-s}\sum_{\mathbf j}U_{\mathbf j}$, with $E_0=U_\varnothing$. Cauchy's inequality and $(M-1)^s\le M^s$ give $E_s^2\ll M^{-1}+E_{s+1}$. Squaring successively and using $M^{-2}\le M^{-1}$ gives
\begin{equation}\label{fourdiff}
 U_\varnothing^{16}\ll M^{-1}+E_4.
\end{equation}
For $s=4$ the fundamental theorem of calculus gives
\[
 (\Delta_{j_4}\cdots\Delta_{j_1}g)''(u)=
 \int_0^{j_1}\!\cdots\!\int_0^{j_4}
 g^{(6)}(u+v_1+\cdots+v_4)\,dv_4\cdots dv_1 .
\]
The integrand has one sign. Writing $J_*=j_1j_2j_3j_4$, the integral lies between $\lambda J_*$ and $C\lambda J_*$. Hence by \eqref{second}
\[
 U_{\mathbf j}\ll (\lambda J_*)^{1/2}
      + Y^{-1}(\lambda J_*)^{-1/2}.
\]
The two averages separate into four identical one-variable sums. Since
$M^{-1}\sum_{j<M}j^{\pm1/2}\ll M^{\pm1/2}$ for positive $j$, \eqref{fourdiff} gives
\begin{equation}\label{balance}
 U_\varnothing^{16}\ll M^{-1}
  +(\lambda M^4)^{1/2}
  +(Y^2\lambda M^4)^{-1/2}.
\end{equation}

\emph{Choice of the differencing length.}
Take
\[
 M=\left\lfloor\min\{Y/10,(P^{-0.03}/\lambda)^{1/4}\}\right\rfloor .
\]
The minimum tends to infinity uniformly and the floor costs at most a factor of two. In particular $M\gg P^{(0.1996-0.03)/4}=P^{0.0424}$, so it is admissible. The second term in \eqref{balance} is at most $P^{-0.015}$. For the last term we have
\[
 Y^2\lambda M^4\gg\min\{\lambda Y^6,Y^2 P^{-0.03}\}
 \gg \min\{P^{8/375},P^{0.368}\}=P^{8/375}
\]
by \eqref{budget}. Therefore
\[
 U_\varnothing\ll
 (P^{-0.0424}+P^{-0.015}+P^{-4/375})^{1/16}
 \ll P^{-1/1500}.
\]
The constants are independent of the piece, $h,l$ and $t$. The total length of all long sums is $O(P/l)$ by disjointness. Combining the discarded blocks, short intervals and long intervals gives
\[
 |S_l(h)|\ll P^{0.999}+P^{0.9992}+(P/l)P^{-1/1500}
 \ll P^{1-0.0006}.
\]
\end{proof}

\section{An upper sieve for the simultaneous constraints}
\begin{lem}\label{sieve}
For $P^{1/30}\le t=d/P\le P/2$ and any $2\le L\le\log P$ integral, the number of primes with $x_p\in I$, $y_p\in J$ and $\|d/r_p\|\le1/(4L)$ is
\[
 \ll \frac{P}{L\log P}+P^{0.9995}.
\]
\end{lem}
\begin{proof}
Set $z=P^{0.000025}$. For the Selberg upper bound put
\[
 G=\sum_{j\le z}\frac{\mu(j)^2}{\varphi(j)},\qquad
 u_j=\frac{\mu(j)}{G\varphi(j)},\qquad
 \lambda_a=a\sum_{j\le z,\ a\mid j}\mu(j/a)u_j\quad(1\le a\le z),
\]
where $\varphi$ is Euler's totient. For a squarefree $j$, the sum of $1/n$ over all integers with radical $j$ is $\prod_{p\mid j}\sum_{k\ge1}p^{-k}=1/\varphi(j)$. Thus $G\ge\sum_{n\le z}1/n$. Also $\lambda_1=1$, $|\lambda_a|\le a$, and
$\sum_{a\le z,\ j\mid a}\lambda_a/a=u_j$ by inversion. Writing $[a,b]$ for the least common multiple and using $\gcd(a,b)=\sum_{j\mid a,\,j\mid b}\varphi(j)$ gives
\[
 \sum_{a,b\le z}\frac{\lambda_a\lambda_b}{[a,b]}
 =\sum_{j\le z}\varphi(j)u_j^2=1/G.
\]
Since $|\lambda_a|\le a$ follows from $\sum_j|u_j|=1$, the total cost of a unit error per pair is $O(z^4)$. The interval $x_n\in I$ contains $P|I|/[a,b]+O(1)$ multiples of $[a,b]$. Consequently $V(n)=(\sum_{a\le z,\ a\mid n}\lambda_a)^2$ equals one at primes in our interval and
\[
 \sum_{x_n\in I}V(n)=P|I|/G+O(z^4).
\]

For $K_L(u)=|L^{-1}\sum_{j=0}^{L-1}\e(ju)|^2$, we have $K_L\ge4/\pi^2$ on $\|u\|\le1/(4L)$ by the sine formula. Its constant coefficient is $1/L$ and its Fourier coefficients are nonnegative and sum to one. Majorize the desired count by
\[
 \frac{\pi^2}4\sum_{x_n\in I,\,y_n\in J} V(n)K_L(d/r_n).
\]
In the constant mode only, drop the restriction on $y_n$ by positivity of $V$. In each nonzero mode, expand $V$ and apply Lemma~\ref{six} or its conjugate with $l=[a,b]\le z^2$. Since $\sum_{a,b\le z}|\lambda_a\lambda_b|\ll z^4$, the count is
\[
 \ll (P/\log z+z^4)/L+z^4P^{0.9994}.
\]
In fact $z^4=P^{0.0001}$ and $\log z=0.000025\log P$. There is no loss of $L$ in the error since the Fourier coefficients are $(L-|h|)/L^2$ for $|h|<L$ and sum to one. This proves the claim.
\end{proof}

\section{Proof of the main theorem}
\begin{proof}[Proof of Theorem~\ref{main}]
Let $0<d\le N/2$ be a factor degree and $t=d/P$. For $x_p\in I$ and $0<y_p<0.1$ we have $q=\lfloor P/x_p\rfloor<p$, $r_p<q$, and $N-pr_p>N/2$ for large $P$. Exclude the primes of Lemma~\ref{exceptions}. Whenever $r_p\ge4$ and $b_p(r_p)<r_p-1$, Lemma~\ref{local} gives
\begin{equation}\label{force}
 \left\|\frac{t}{x_py_p}\right\|
 \le b_p(r_p)/r_p\ll\sqrt{PD/r_p}.
\end{equation}
In particular this applies throughout $I\times J$ for large $P$, with right side $O(\sqrt D)$. By \eqref{box} and the prime number theorem this box contains $\sim |I||J|P/\log P$ primes, with a negligible number excluded.

\emph{Large $t$.}
For $t\ge P^{1/30}$ take $L=\lfloor c/\sqrt D\rfloor$ with $c>0$ sufficiently small. Equation~\eqref{force} puts all remaining primes of the box within the bound of Lemma~\ref{sieve}, which is $o(P/\log P)$. This is impossible since $L\to\infty$ and $P^{-0.0005}\log P\to0$.

\emph{Moving intervals.}
Let $1\le t<P^{1/30}$. Choose a half-integer $w\in\Z+1/2$ nearest to $13t$. Then $12.5\le w/t\le13.5$. For each $x\in I$, the number $t/(xw)$ lies in $(0.068,0.079)$. Partition $I$ into $O(t)$ intervals $U$ of length at most $10^{-5}/t$. For the midpoint $x_0$ of each take $V_U$ of radius $10^{-5}/t$ about $t/(x_0w)$. On $U\times V_U$ one has
\[
 |t/(xy)-w|<1/8
\]
by the mean value theorem, since each first partial derivative of $t/(xy)$ on the box is bounded by $300t$. Sum \eqref{box} over these intervals. The main term is $\asymp P/t$ by the prime number theorem on the full fixed $I$. The error is $O(tP^{13/14+1/1000})=o(P/t)$ because $2/30+13/14+1/1000<1$. The excluded primes have negligible weight. This contradicts \eqref{force}.

\emph{Bounded $t$.}
On $0.02\le t\le1$, if admissible degrees occurred for arbitrarily large $N$, pass to a subsequence with $t\to t_0$ in this compact interval. There is a fixed open rectangle inside $I\times J$ on which $t_0/(xy)$ stays a positive distance from the integers, by strict variation in $y$. Equations \eqref{box} and \eqref{force} again contradict each other.

\emph{Small $t$.}
Suppose $K D\le t<0.02$ for a large absolute constant $K$. Use $x_p\in I$ and $3t<y_p<3.5t$. By \eqref{box} this gives logarithmic weight $\gg Pt$, which dominates the exceptional weight. Here $3d<r_p<4d$. By \eqref{b}, $b_p(r_p)/r_p\ll K^{-1/2}$. Choose $K$ so this is less than $1/5$. Then \eqref{force} applies, contradicting $\|d/r_p\|>1/4$. We conclude $d<KPD$.

Finally, if every irreducible factor had degree at most $N/2$, each would have degree below $KPD$. Multiply factors with multiplicity until the degree first reaches $KPD$. This gives a divisor of degree in $[KPD,2KPD)$, impossible for large $N$. The complement of the unique factor of degree greater than $N/2$ has degree below $KPD$, as claimed.
\end{proof}
\paragraph{Computational assistance.}
OpenAI's ChatGPT assisted with the mathematical arguments, literature search, checks and preparation of the manuscript. The proof uses no numerical experiments.

\end{document}